\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amsthm,amssymb,mathtools}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\CC}{\mathcal{C}}
\newcommand{\PP}{\mathcal{P}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\dd}{\mathbin{\dot{\cup}}}

\title{Primitive permutation groups synchronize every singular map with at most two nonsingleton fibres}
\author{Ian D'Ambrosio\thanks{Nth Research Collective.}}
\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
Every primitive permutation group on a finite nonempty set synchronizes every singular transformation of that set whose kernel has at most two nonsingleton classes. This resolves the full $(p,q,1,\ldots,1)$ family for all $p,q > 1$ in Problem~9.4 posed by Ara\'ujo, Bentz, Cameron, Royle, and Schaefer (2016), extending the previously known cases $q \le 3$ and $p \ge 1 + q(q-1)/2$. The second family in Problem~9.4, consisting of maps of kernel type $(2,\ldots,2,1,\ldots,1)$ with arbitrarily many classes of size two, remains open. For a hypothetical nonsynchronizing monoid containing a primitive group, the proof compares two equal-sized vertex sets in the graph of pairs that no monoid element can merge: a degree-saturation count gives a strict lower bound on the induced edges of the non-unique-preimage set, while uniform colour balance forces those edges to form a matching when at most two outputs have multiple preimages. The main theorem is formally verified end to end in Lean~4 against a separately compiled specification using only the standard axioms.
\end{abstract}

\section{Introduction and main result}

Let $X$ be a finite nonempty set of cardinality $n = |X|$, and write $\Sym(X)$ for the symmetric group on $X$. A subgroup $G \le \Sym(X)$ is \emph{primitive} if $G$ acts transitively on $X$ and preserves no equivalence relation on $X$ other than equality and the universal relation $X \times X$. A transformation $f : X \to X$ is \emph{singular} if $f$ is not injective. A \emph{fibre} (or \emph{kernel class}) of $f$ is a nonempty preimage $f^{-1}(y)$ with $y \in f(X)$, and the \emph{kernel type} of $f$ is the multiset of sizes of its fibres, written in non-increasing order. We say that $G$ \emph{synchronizes} $f$ if the transformation monoid $\langle G, f \rangle$ generated by $G$ and $f$ under composition (including the identity map $\mathrm{id}_X$) contains a constant map.

\begin{theorem}\label{thm:main}
Let $X$ be a finite nonempty set, let $G \le \Sym(X)$ be a primitive permutation group, and let $f : X \to X$ be a singular map with at most two nonsingleton fibres. Then $G$ synchronizes $f$: the transformation monoid $\langle G, f \rangle$ contains a constant map.
\end{theorem}

Because $\langle G, f \rangle \subseteq M$ for every transformation monoid $M$ on $X$ containing $G$ and $f$, Theorem~\ref{thm:main} is equivalent to saying that any transformation monoid on $X$ containing a primitive group and a singular map with at most two nonsingleton fibres contains a constant map.

\paragraph{Lean~4 statement.}
Theorem~\ref{thm:main} is formally proved in Lean~4 as the theorem \texttt{Solution.answer} matching the separately compiled specification \texttt{Challenge.frozen} (universe-polymorphic over any finite nonempty type \texttt{X : Type u}):
\begin{quote}\small\ttfamily\raggedright
def frozen : Prop :=\\
\quad $\forall$ (X : Type u) [Fintype X] [Nonempty X] (G : Subgroup (Equiv.Perm X))\\
\qquad (f : X $\to$ X), Primitive G $\to$ $\neg$ Function.Injective f $\to$ AtMostTwo f $\to$\\
\qquad $\exists$ w : Function.End X, w $\in$ Generated G f $\wedge$ $\exists$ a : X, $\forall$ x : X, w x = a
\end{quote}
Here \texttt{Primitive G} encodes transitivity and triviality of every \texttt{G}-invariant equivalence relation, \texttt{AtMostTwo f} forbids three distinct outputs with at least two preimages each, and \texttt{Generated G f} is \texttt{Submonoid.closure} of $G \cup \{f\}$ inside \texttt{Function.End X}. Section~\ref{sec:verification} details the build, axiom audit, and exact boundary between machine-checked and paper-only statements.

\paragraph{Context and exact scope.}
Ara\'ujo, Bentz, Cameron, Royle, and Schaefer \cite{AB} disproved the conjecture that every primitive group synchronizes every nonuniform transformation (Theorem~1.1 of \cite{AB}) and posed Problem~9.4: prove that every primitive permutation group synchronizes maps of kernel types
\[
  (2,\ldots,2,1,\ldots,1) \qquad\text{or}\qquad (p,q,1,\ldots,1)
\]
for all $p, q > 1$. Theorem~\ref{thm:main} settles the entire $(p,q,1,\ldots,1)$ family for all integers $p, q \ge 2$ and every number of singleton fibres (including zero singletons, i.e., kernel type $(p,q)$), as well as the single-nonsingleton-fibre family $(p,1,\ldots,1)$. It does \emph{not} settle the $(2,\ldots,2,1,\ldots,1)$ family when three or more classes of size two are present.

Previously known partial cases within the two-nonsingleton-fibre family are:
\begin{itemize}
  \item Ara\'ujo and Cameron \cite{AC} proved synchronization for a single nonsingleton fibre $(p,1,\ldots,1)$, for rank $2$ (which covers $(p,q)$ with no singletons), and for rank $n-2$ (which covers $(2,2,1,\ldots,1)$).
  \item Ara\'ujo, Bentz, Cameron, Royle, and Schaefer \cite{AB} proved synchronization for $(p,2,1,\ldots,1)$ with $p \ge 3$ (Theorem~4.8), for $(p,3,1,\ldots,1)$ with $p \ge 3$ (Corollary~5.4), for ranks $n-3$ and $n-4$ (Theorems~1.2 and~6.1), and for unbalanced kernel types $(p, q, 1, \ldots, 1)$ with $p \ge l_{q-1} = 1 + q(q-1)/2$ (Theorem~5.3, where $l_1 = 2$ and $l_d = l_{d-1} + d$).
\end{itemize}
The earlier bounds left open all intermediate cases $4 \le q \le p < 1 + q(q-1)/2$ with singleton fibres present, the smallest being $(4,4,1,\ldots,1)$ (for instance, on $16$ points with $8$ singletons, where $q=4$ and $4 < l_3 = 7$). Surveys and group-level classifications of synchronizing groups \cite{ACS,Soicher,Cameron2026} ask which primitive groups synchronize \emph{all} singular maps rather than which kernel types are synchronized by \emph{all} primitive groups.

\paragraph{Central idea and dependency map.}
Assume for contradiction that $M = \langle G, f \rangle$ contains no constant map, and choose $t \in M$ of minimum rank $r = |t(X)|$, so $1 < r < n$. Let $\Gamma$ be the simple graph on $X$ in which two vertices are adjacent if no element of $M$ merges them. On the domain side of $f$, let $S$ be the union of singleton fibres of $f$ and $K = X \setminus S$ the union of nonsingleton fibres. On the codomain side, let $T = f(S)$ and $L = X \setminus T = A \dd D$, where $A = f(K)$ is the set of multiply-hit outputs and $D = X \setminus f(X)$ is the set of omitted outputs. Because $f$ maps $S$ bijectively onto $T$, we have $|K| = |L|$.

The proof splits into two branches that meet in the proof of Theorem~\ref{thm:main}:
\begin{enumerate}
  \item \emph{Graph structure (Section~\ref{sec:graph}).} Lemma~\ref{lem:cl} constructs $r$-cliques $\CC$ and $r$-colourings $\PP$ from $t$, proving point separation and clique separation. From Lemma~\ref{lem:cl}, Lemma~\ref{lem:balance} deduces uniform colour-class sizes $|c^{-1}(i)| = n/r$, and Lemma~\ref{lem:gap} recovers the neighbourhood-gap bound $|N(x) \setminus N(y)| \ge 2$ of \cite[Corollary~4.5]{AB}.
  \item \emph{Two-sided counting (Section~\ref{sec:counting}).} Using regularity of $\Gamma$ and Lemma~\ref{lem:gap}, Proposition~\ref{prop:edges} proves that every singular $f \in M$ satisfies the induced-edge lower bound $2e(L) \ge 2e(K) \ge 2|K| - |A| > |L|$. Using Lemma~\ref{lem:cl} and Lemma~\ref{lem:balance}, Proposition~\ref{prop:palette} proves that every $c \in \PP$ satisfies $c(L) = c(A)$, so if $|c(A)| \le 2$ for every $c \in \PP$ then the induced subgraph $\Gamma[L]$ has maximum degree at most $1$ and hence $2e(L) \le |L|$.
\end{enumerate}
When $|A| \le 2$, the two bounds $2e(L) > |L|$ and $2e(L) \le |L|$ contradict each other, proving Theorem~\ref{thm:main}. Without restricting $|A|$, the same contradiction yields Corollary~\ref{cor:three} in Section~\ref{sec:scope}: some $u \in M$ sends three outputs in $A$ into three distinct fibres of $t$.

\paragraph{Worked example.}
To see why primitivity is essential, take $X = \{0,1,2,3\}$ and $f : X \to X$ defined by $f(0)=f(2)=0$ and $f(1)=f(3)=1$, which has kernel type $(2,2)$, so $S = T = \varnothing$, $K = L = X$, $A = \{0,1\}$, and $D = \{2,3\}$. With the primitive alternating group $G = A_4$ and the $3$-cycle $g = (1\ 2\ 3) \in A_4$ (mapping $0 \mapsto 0$, $1 \mapsto 2$, $2 \mapsto 3$, $3 \mapsto 1$), the composition $f \circ g \circ f$ sends every $x \in X$ to $0$, so $\langle A_4, f \rangle$ has minimum rank $1$. By contrast, with the transitive imprimitive cyclic group $C_4 = \langle (0\ 1\ 2\ 3) \rangle$, every generator preserves the parity partition $\{\{0,2\}, \{1,3\}\}$, so $\langle C_4, f \rangle$ has minimum rank $2$ and contains no constant map. Both degree-four controls are checked in the companion script \texttt{replay/verify.py}.

\section{The graph of non-mergeable pairs}\label{sec:graph}

Throughout Sections~\ref{sec:graph} and~\ref{sec:counting}, fix a finite nonempty set $X$ of size $n$, a primitive permutation group $G \le \Sym(X)$, and a singular map $f : X \to X$. Let $M = \langle G, f \rangle$, and assume for contradiction that $M$ contains no constant map. (If $n = 1$, no singular map exists; if $n = 2$, every singular map is already constant. Thus our contradiction hypothesis implies $n \ge 3$.)

Write $\rank(u) = |u(X)|$ for any $u \in M$. Choose $t \in M$ of minimum rank $r = \rank(t)$, and set $R = t(X)$. Because $X$ is nonempty and $M$ contains no constant, $r > 1$. Because $f \in M$ is singular on the finite set $X$, we have $r \le \rank(f) < n$. Thus $1 < r < n$.

Define two finite families associated with $t$:
\[
  \CC = \{ v(R) : v \in M \}, \qquad \PP = \{ t \circ u : u \in M \}.
\]
Define the simple graph $\Gamma$ on vertex set $X$ by declaring $x$ and $y$ adjacent (written $x \sim y$) if
\[
  c(x) \ne c(y) \quad\text{for every } c \in \PP.
\]
Equivalently, $x \sim y$ if and only if no $u \in M$ satisfies $u(x) = u(y)$: if $u(x) = u(y)$ then $c = t \circ u \in \PP$ satisfies $c(x) = c(y)$, and conversely every $c \in \PP$ lies in $M$. Since $t = t \circ \mathrm{id}_X \in \PP$ satisfies $t(x) = t(x)$, $\Gamma$ is irreflexive; symmetry is immediate.

Every $w \in M$ is an endomorphism of $\Gamma$: if $x \sim y$ and $u \in M$, then $(t \circ (u \circ w))(x) \ne (t \circ (u \circ w))(y)$ since $u \circ w \in M$, so $w(x) \sim w(y)$. Because $G \subseteq M$ consists of permutations whose inverses also lie in $G \subseteq M$, the group $G$ acts on $\Gamma$ by automorphisms. Write $N(x) = \{y \in X : x \sim y\}$ for the neighbourhood of $x$ in $\Gamma$. By transitivity of $G$, $\Gamma$ is $k$-regular for some integer $k = |N(x)|$.

\begin{lemma}\label{lem:cl}
The families $\CC$ and $\PP$ satisfy the following properties:
\begin{enumerate}
  \item[(a)] Every $C \in \CC$ has size $r$, and every $c \in \PP$ maps $C$ bijectively onto $R$. In particular, every $C \in \CC$ is a clique of $\Gamma$.
  \item[(b)] The maps in $\PP$ separate points: if $c(x) = c(y)$ for every $c \in \PP$, then $x = y$.
  \item[(c)] For any distinct $x, z \in X$, some $C \in \CC$ satisfies $x \in C$ and $z \notin C$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Write $C = v(R)$ and $c = t \circ u$ with $u, v \in M$. Then $|C| = |v(R)| \le |R| = r$, and $c(C) = (t \circ u \circ v \circ t)(X) \subseteq t(X) = R$. Because $t \circ u \circ v \circ t \in M$, the minimality of $r$ gives $|c(C)| \ge r$. Combining $r \le |c(C)| \le |C| \le r$ with $c(C) \subseteq R$ and $|R| = r$ shows that $|C| = r$, $c(C) = R$, and $c|_C : C \to R$ is a bijection. In particular, any distinct $x, y \in C$ satisfy $c(x) \ne c(y)$ for all $c \in \PP$, so $C$ is a clique.

(b) Define $x \equiv y$ if $c(x) = c(y)$ for every $c \in \PP$. This is an equivalence relation on $X$. It is $G$-invariant because for any $g \in G$ and $c = t \circ u \in \PP$, we have $c \circ g = t \circ (u \circ g) \in \PP$. It is not universal because $t \in \PP$ has $\rank(t) = r > 1$, so $t(x) \ne t(y)$ for some $x, y \in X$. By primitivity of $G$, the relation $\equiv$ is equality.

(c) For each $x \in X$, set $\CC_x = \{C \in \CC : x \in C\}$. For every $g \in G$ and $C = v(R) \in \CC$, we have $g(C) = (g \circ v)(R) \in \CC$, and the bijection $C \mapsto g(C)$ on $\CC$ maps $\CC_x$ onto $\CC_{g(x)}$. By transitivity of $G$, all sets $\CC_x$ have the same size $\lambda$. Since $R = \mathrm{id}_X(R) \in \CC$ is nonempty, $\lambda > 0$.

Define $x \approx z$ if $\CC_x = \CC_z$. This is a $G$-invariant equivalence relation because $C \mapsto g(C)$ permutes $\CC$ and preserves membership. It is not universal because $R \in \CC$ satisfies $0 < |R| = r < n$, so picking $x \in R$ and $w \in X \setminus R$ gives $R \in \CC_x \setminus \CC_w$ and hence $\CC_x \ne \CC_w$. By primitivity of $G$, the relation $\approx$ is equality. Thus for distinct $x, z \in X$ we have $\CC_x \ne \CC_z$; since $|\CC_x| = |\CC_z| = \lambda$ is finite, $\CC_x \setminus \CC_z$ is nonempty.
\end{proof}

\begin{lemma}\label{lem:balance}
For every $c \in \PP$ and every $i \in R$, we have $|c^{-1}(i)| = n/r$.
\end{lemma}

\begin{proof}
Fix $c \in \PP$ and $i \in R$, and count the incidence set $\{(x, C) \in c^{-1}(i) \times \CC : x \in C\}$ in two ways. Each $x \in c^{-1}(i)$ belongs to $|\CC_x| = \lambda$ members of $\CC$, giving $\lambda |c^{-1}(i)|$. By Lemma~\ref{lem:cl}(a), each $C \in \CC$ is mapped bijectively onto $R$ by $c$, so each $C \in \CC$ contains exactly one $x \in c^{-1}(i)$, giving $|\CC|$. Hence $\lambda |c^{-1}(i)| = |\CC|$. Because $\lambda > 0$, the cardinality $|c^{-1}(i)| = |\CC|/\lambda$ is independent of $i \in R$. Since $\{c^{-1}(i) : i \in R\}$ partitions $X$, we obtain $r |c^{-1}(i)| = n$, so $|c^{-1}(i)| = n/r$.
\end{proof}

The next lemma is a self-contained proof of \cite[Corollary~4.5]{AB} in our notation.

\begin{lemma}\label{lem:gap}
For all distinct $x, y \in X$, we have $|N(x) \setminus N(y)| \ge 2$.
\end{lemma}

\begin{proof}
Suppose for contradiction that $|N(x) \setminus N(y)| \le 1$. Since $\Gamma$ is irreflexive, $x \notin N(x)$; since $x \ne y$, we can choose $z \ne x$ such that $N(x) \setminus N(y) \subseteq \{z\}$ (taking $z$ to be the sole element of $N(x) \setminus N(y)$ if nonempty, and $z = y$ if empty). By Lemma~\ref{lem:cl}(c), there exists $C \in \CC$ with $x \in C$ and $z \notin C$.

By Lemma~\ref{lem:cl}(a), $C$ is a clique, so every $w \in C \setminus \{x\}$ lies in $N(x)$. Since $z \notin C$, we have $w \ne z$, so $w \notin N(x) \setminus N(y)$ and therefore $w \in N(y)$. Thus $C \setminus \{x\} \subseteq N(y)$. Now take any $c \in \PP$. Because $y$ is adjacent to every $w \in C \setminus \{x\}$, we have $c(y) \notin c(C \setminus \{x\})$. By Lemma~\ref{lem:cl}(a), $c$ maps $C$ bijectively onto $R$, so $c(C \setminus \{x\}) = R \setminus \{c(x)\}$. Since $c(y) \in R$, this forces $c(y) = c(x)$. As $c \in \PP$ was arbitrary, Lemma~\ref{lem:cl}(b) yields $y = x$, contradicting $x \ne y$.
\end{proof}

\section{Counting on opposite sides of a singular map}\label{sec:counting}

Keep the assumptions and notation of Section~\ref{sec:graph}. Partition the domain $X$ of $f$ into the set of singleton-fibre points and its complement, and partition the codomain accordingly:
\[
  S = \{x \in X : f^{-1}(f(x)) = \{x\}\}, \qquad K = X \setminus S,
\]
\[
  T = f(S), \qquad L = X \setminus T, \qquad A = f(K), \qquad D = X \setminus f(X).
\]
Notice that $T \cap A = \varnothing$: if $f(s) = f(k)$ with $s \in S$, then $k \in f^{-1}(f(s)) = \{s\} \subseteq S$, so $k \notin K$. Because $f(X) = T \cup A$, it follows that $L = A \dd D$. Moreover, the restriction $f|_S : S \to T$ is a bijection: surjectivity holds by definition of $T$, and if $f(s_1) = f(s_2)$ with $s_1 \in S$, then $s_2 \in f^{-1}(f(s_1)) = \{s_1\}$. Hence $|S| = |T|$ and $|K| = |L|$. Note that $S$ may be empty (when $f$ has no singleton fibres).

For any subset $U \subseteq X$, write $e(U)$ for the number of unordered edges of $\Gamma$ with both endpoints in $U$, and write $d_U(x) = |N(x) \cap U|$ for the number of neighbours of $x \in X$ inside $U$. Thus $\sum_{x \in U} d_U(x) = 2e(U)$.

\begin{proposition}\label{prop:edges}
Under the assumptions of Section~\ref{sec:graph}, every singular map $f \in M$ satisfies
\[
  2e(L) \ge 2e(K) \ge 2|K| - |A| > |L|.
\]
\end{proposition}

\begin{proof}
First we prove $e(K) \le e(L)$. For any subset $U \subseteq X$, write $e(U, X \setminus U)$ for the number of edges with one endpoint in $U$ and one in $X \setminus U$. Because $\Gamma$ is $k$-regular, summing degrees over $U$ gives $k|U| = 2e(U) + e(U, X \setminus U)$. Substituting $e(U, X \setminus U) = k|U| - 2e(U)$ into $e(X) = e(U) + e(U, X \setminus U) + e(X \setminus U)$ yields
\[
  e(X \setminus U) = e(X) - k|U| + e(U).
\]
Since $f \in M$ is an endomorphism of $\Gamma$ and is injective on $S$ with $f(S) = T$, the map $\{u, v\} \mapsto \{f(u), f(v)\}$ injects the edge set of $\Gamma[S]$ into that of $\Gamma[T]$, so $e(S) \le e(T)$. Applying the complement identity to $U = K$ (where $X \setminus K = S$) and $U = L$ (where $X \setminus L = T$) and using $|K| = |L|$ gives
\[
  e(X) - k|K| + e(K) = e(S) \le e(T) = e(X) - k|L| + e(L),
\]
whence $e(K) \le e(L)$, and therefore $2e(L) \ge 2e(K)$.

Next, for any $x \in K$, the endomorphism $f$ maps $N(x) \cap S$ injectively into $N(f(x)) \cap T$. Hence $|N(x) \cap S| \le |N(f(x)) \cap T|$. Because $\Gamma$ is $k$-regular, $d_K(x) = k - |N(x) \cap S|$ and $d_L(f(x)) = k - |N(f(x)) \cap T|$, so
\begin{equation}\label{eq:deg-inj}
  d_K(x) \ge d_L(f(x)),
\end{equation}
with equality if and only if $f(N(x) \cap S) = N(f(x)) \cap T$.

We claim that $d_K(x) \ge 1$ for every $x \in K$. Suppose to the contrary that $d_K(x) = 0$ for some $x \in K$. Then \eqref{eq:deg-inj} forces $d_L(f(x)) = 0$ and equality holds in \eqref{eq:deg-inj} at $x$, so $f(N(x) \cap S) = N(f(x)) \cap T$. Since $x \in K$, its fibre has size at least $2$; pick $y \ne x$ with $f(y) = f(x)$. If $y$ had a neighbour $w \in K$, then $f(w)$ would be a neighbour of $f(y) = f(x)$ in $f(K) = A \subseteq L$, contradicting $d_L(f(x)) = 0$. Hence $d_K(y) = 0$ as well, so equality also holds in \eqref{eq:deg-inj} at $y$, giving
\[
  f(N(x) \cap S) = N(f(x)) \cap T = N(f(y)) \cap T = f(N(y) \cap S).
\]
Because $f$ is injective on $S$ and $N(x), N(y) \subseteq S$, this forces $N(x) = N(y)$, contradicting Lemma~\ref{lem:gap}.

We next claim that each fibre $f^{-1}(a)$ ($a \in A$) contains at most one vertex $x$ with $d_K(x) = 1$. Suppose distinct $x, y \in f^{-1}(a)$ both satisfy $d_K(x) = d_K(y) = 1$. Since $d_K(x) = 1$, there exists a neighbour $w \in N(x) \cap K$; its image $f(w)$ lies in $N(a) \cap A \subseteq N(a) \cap L$, so $d_L(a) \ge 1$. Combined with \eqref{eq:deg-inj} at $x$, this forces $d_L(a) = 1 = d_K(x) = d_K(y)$. Thus equality holds in \eqref{eq:deg-inj} at both $x$ and $y$, so $f(N(x) \cap S) = N(a) \cap T = f(N(y) \cap S)$. Injectivity of $f|_S$ yields $N(x) \cap S = N(y) \cap S$. Consequently $N(x) \setminus N(y) \subseteq N(x) \cap K$, which has size $d_K(x) = 1$, again contradicting Lemma~\ref{lem:gap}.

Therefore, in every fibre $f^{-1}(a)$ ($a \in A$), all vertices satisfy $d_K(x) \ge 1$ and at most one satisfies $d_K(x) = 1$, so
\[
  \sum_{x \in f^{-1}(a)} d_K(x) \ge 1 + 2\bigl(|f^{-1}(a)| - 1\bigr) = 2|f^{-1}(a)| - 1.
\]
Summing over all $a \in A$ gives $2e(K) = \sum_{x \in K} d_K(x) \ge 2|K| - |A|$. Finally, every $a \in A$ has $|f^{-1}(a)| \ge 2$, so $|K| = \sum_{a \in A} |f^{-1}(a)| \ge 2|A|$. Because $f$ is singular, $K$ and hence $A$ are nonempty, so $|A| \ge 1$ and therefore $2|K| - |A| \ge |K| + |A| > |K| = |L|$.
\end{proof}

\begin{proposition}\label{prop:palette}
For every $c \in \PP$ and every $i \in R$,
\[
  |L \cap c^{-1}(i)| = \sum_{\substack{a \in A \\ c(a) = i}} |f^{-1}(a)|.
\]
In particular, $c(L) = c(A)$. If $|c(A)| \le 2$ for every $c \in \PP$, then every vertex of $L$ has degree at most $1$ in the induced subgraph $\Gamma[L]$, so $2e(L) \le |L|$.
\end{proposition}

\begin{proof}
Fix $c \in \PP$ and $i \in R$. Since $c = t \circ u$ with $u \in M$, we also have $c \circ f = t \circ (u \circ f) \in \PP$. By Lemma~\ref{lem:balance}, $|c^{-1}(i)| = n/r = |(c \circ f)^{-1}(i)|$. Partitioning $X = T \dd L$ on the left and $X = S \dd K$ on the right gives
\[
  |T \cap c^{-1}(i)| + |L \cap c^{-1}(i)| = |S \cap (c \circ f)^{-1}(i)| + |K \cap (c \circ f)^{-1}(i)|.
\]
Because $f|_S : S \to T$ is a bijection, $x \in S \cap (c \circ f)^{-1}(i)$ if and only if $f(x) \in T \cap c^{-1}(i)$, so $|T \cap c^{-1}(i)| = |S \cap (c \circ f)^{-1}(i)|$. Subtracting leaves
\[
  |L \cap c^{-1}(i)| = |K \cap (c \circ f)^{-1}(i)| = \sum_{\substack{a \in A \\ c(a) = i}} |f^{-1}(a)|,
\]
since $K = \bigsqcup_{a \in A} f^{-1}(a)$ and $c(f(x)) = c(a)$ for $x \in f^{-1}(a)$.

Because $|f^{-1}(a)| \ge 2 > 0$ for every $a \in A$, the right-hand side is positive if and only if $i \in c(A)$. Hence $c(L) = c(A)$.

Now suppose $|c(A)| \le 2$ for every $c \in \PP$, so $|c(L)| \le 2$ for every $c \in \PP$. Let $y \in L$ and suppose $x, z \in N(y) \cap L$. For every $c \in \PP$, both $c(x)$ and $c(z)$ belong to $c(L) \setminus \{c(y)\}$, which has size at most $1$, so $c(x) = c(z)$. By Lemma~\ref{lem:cl}(b), $x = z$. Thus $d_L(y) \le 1$ for every $y \in L$, and summing over $y \in L$ yields $2e(L) = \sum_{y \in L} d_L(y) \le |L|$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Assume for contradiction that $M = \langle G, f \rangle$ contains no constant map. Since $f$ has at most two nonsingleton fibres, $|A| \le 2$, so $|c(A)| \le |A| \le 2$ for every $c \in \PP$. Proposition~\ref{prop:palette} gives $2e(L) \le |L|$, contradicting Proposition~\ref{prop:edges}, which gives $2e(L) > |L|$. Therefore $\langle G, f \rangle$ contains a constant map.
\end{proof}

\section{Consequences, scope, and formal verification}\label{sec:scope}

\subsection{Three-colour separation and the threshold of two fibres}

Propositions~\ref{prop:edges} and~\ref{prop:palette} apply to any singular map in a nonsynchronizing primitive monoid without bounding $|A|$.

\begin{corollary}\label{cor:three}
Let $M$ be a transformation monoid on a finite nonempty set $X$ containing a primitive permutation group and no constant map. Let $t \in M$ have minimum rank, and let $f \in M$ be any singular map. Then there exists $u \in M$ that maps three distinct outputs of $f$ having multiple preimages into three distinct fibres of $t$.
\end{corollary}

\begin{proof}
Let $A$ be the set of outputs of $f$ with at least two preimages. If no $u \in M$ maps three points of $A$ into three distinct fibres of $t$, then $|(t \circ u)(A)| \le 2$ for every $u \in M$, i.e., $|c(A)| \le 2$ for every $c \in \PP$. Proposition~\ref{prop:palette} then gives $2e(L) \le |L|$, contradicting Proposition~\ref{prop:edges}.
\end{proof}

\begin{remark}[Scope of the threshold two]\label{rem:grid}
Without additional hypotheses on the kernel type (such as nonuniformity or the presence of singleton fibres), the bound of two nonsingleton fibres in Theorem~\ref{thm:main} cannot be raised to three. This is already shown by the well-known grid obstruction of Ara\'ujo and Cameron \cite[after Theorem~4]{AC} (the coordinate-sum colouring of the Hamming graph $H(2,3)$, cf.\ \cite[Section~3]{Soicher}). Explicitly, on $X = \{0,1,2\}^2$, let $G = S_3 \wr S_2$ act by independent permutations of the coordinate values and coordinate swap. This action is transitive with two orbits on unordered pairs of distinct points (pairs agreeing in one coordinate and pairs agreeing in zero coordinates), and both orbital graphs are connected, so $G$ is primitive. Every element of $G$ and the rank-$3$ map $f(i,j) = (0, i + j \bmod 3)$ preserve adjacency defined by agreement in exactly one coordinate, so $\langle G, f \rangle$ contains no constant map. Here $f$ has three nonsingleton fibres (kernel type $(3,3,3)$, uniform, zero singletons). This example leaves open whether every primitive group synchronizes all \emph{nonuniform} maps with three nonsingleton fibres, including maps of kernel type $(p,q,r,1,\ldots,1)$ with singletons present.
\end{remark}

\subsection{Formal verification and replay}\label{sec:verification}

\paragraph{What Lean~4 verifies.}
The Lean~4 development proves Theorem~\ref{thm:main} end to end with no \texttt{sorry}, no \texttt{admit}, and no \texttt{native\_decide}. The toolchain is pinned to \texttt{leanprover/lean4:v4.34.1} with Mathlib commit
\[
  \texttt{d13f23b723b8a846827a245b89c10fc7d3f11612}.
\]
The verification consists of three files compiled in order by \texttt{lean/build.sh}:
\begin{enumerate}
  \item \texttt{lean/Challenge.lean} imports Mathlib only; it defines \texttt{Primitive}, \texttt{AtMostTwo}, \texttt{Generated}, and \texttt{frozen} in namespace \texttt{Challenge}, matching Theorem~\ref{thm:main} verbatim at arbitrary universe level~\texttt{u}.
  \item \texttt{lean/Solution.lean} instantiates the graph proof in \texttt{TwoFibresCore.lean} (derived from the seed proof \texttt{Primitive.lean} with universe-polymorphic binders) on the exact submonoid \texttt{Challenge.Generated G f}, proving \texttt{Solution.answer} of type \texttt{Challenge.frozen.\{u\}}.
  \item \texttt{lean/Match.lean} imports the separately compiled \texttt{Challenge} and \texttt{Solution} modules and verifies the match
  \[
    \texttt{example : Challenge.frozen := @Solution.answer.}
  \]
\end{enumerate}
Running \texttt{\#print axioms Solution.answer} reports only the three standard axioms:
\[
  \texttt{[propext, Classical.choice, Quot.sound]}.
\]
The local Lean sources declare no custom axioms, notation, macros, elaborators, instances, or runtime overrides.

\paragraph{Exact boundary between Lean~4 and paper-only statements.}
In the final step of the proof of Theorem~\ref{thm:main}, the Lean formalization uses the weaker lower bound $2e(K) \ge |K|$ (from $d_K(x) \ge 1$ for all $x \in K$) together with $2e(K) \le 2e(L) \le |L| = |K|$ to force $d_K(x) = 1$ for every $x \in K$, and then derives a contradiction from any colliding pair $x \ne y$ in $K$ (\texttt{Witness.equal\_one} and \texttt{Witness.impossible}). Likewise, \texttt{Witness.two\_colors} proves $c(L) \subseteq \{c(a), c(b)\}$ directly without recording the fibre-sum formula. Thus:
\begin{itemize}
  \item \emph{Machine-checked in Lean~4:} Theorem~\ref{thm:main} (\texttt{Challenge.frozen} / \texttt{Solution.answer}), including all auxiliary graph, clique, balance, neighbourhood-gap, and degree-saturation lemmas needed for it.
  \item \emph{Proved on paper only:} the sharper intermediate bound $2e(K) \ge 2|K| - |A|$ in Proposition~\ref{prop:edges}, the exact multiplicity identity $|L \cap c^{-1}(i)| = \sum_{a \in A,\, c(a) = i} |f^{-1}(a)|$ in Proposition~\ref{prop:palette}, Corollary~\ref{cor:three}, and Remark~\ref{rem:grid}.
\end{itemize}
The Python~3 standard-library script \texttt{replay/verify.py} independently verifies the degree-four positive control ($A_4$ with kernel type $(2,2)$, minimum rank $1$), the degree-four imprimitive negative control ($C_4$ with the same map, minimum rank $2$), and the degree-nine grid obstruction of Remark~\ref{rem:grid} together with all finite counting identities on its monoid. No finite enumeration is used to establish Theorem~\ref{thm:main}.

\paragraph{Research-system disclosure.}
Proof discovery, Lean~4 formalization, literature verification, and manuscript preparation received material assistance from Beyond, a research system operated by Nth Research Collective. The author reviewed, verified, and accepts full responsibility for the mathematical arguments, formalization, and text.

\end{document}